\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[left=0.68in,right=0.68in,top=0.48in,bottom=0.48in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={An elementary proof of Pan's falling-factorial difference conjecture},
  pdfauthor={Responsible person: Yufeng Liu}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\rise}[2]{#1^{\overline{#2}}}
\newcommand{\fall}[2]{(#1)_{#2}}

\title{An elementary proof of Pan's falling-factorial difference conjecture}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{4 January 2027}

\begin{document}
\maketitle

\begin{abstract}
We prove Conjecture~1.2 of Junyao Pan (\emph{Two Identities}, arXiv:2104.10346v1), which asserts that for positive integers $k, m, n, i$ with $1 < 2k \le m$, $1 < 2k \le n - m$, and $1 \le i \le k$,
\[
P_k^{k-i}\bigl(P_{n-k}^i - P_{n-k-m}^i\bigr) = m \sum_{r=1}^i \sum_{s=0}^{k-i} \binom{i}{r}\binom{k-i}{s} P_{m-r-s-1}^{r-1} P_{r+s-1}^s P_{n-k+r+s-m}^{i-r} P_{k-r-s}^{k-i-s},
\]
where $P_x^t = \fall{x}{t} = x(x-1)\cdots(x-t+1)$ denotes the falling factorial. More generally, we establish an unrestricted three-variable polynomial identity over $\mathbb{Z}$:
\[
\fall{Z}{d}\bigl(\fall{X+Y+1}{i} - \fall{Y}{i}\bigr) = (X+1) \sum_{r=1}^i \sum_{s=0}^d \binom{i}{r}\binom{d}{s} \fall{X-r-s}{r-1}\,\rise{r}{s}\,\fall{Y+r+s}{i-r}\,\fall{Z-r-s}{d-s}
\]
for all $X, Y, Z \in \mathbb{Z}$, $i \ge 1$, and $d \ge 0$. In particular, the natural-number identity holds on the strictly wider domain $1 \le i \le k$, $k+1 \le m$, and $k+m \le n$. Our proof is entirely elementary over $\mathbb{Z}$, using finite sums and unit forward differences only: Newton expansion and an Abel-type falling-factorial moment identity reduce the double sum to $\sum_{j=0}^d \binom{d}{j}\fall{Z}{d-j}\Delta_a^j T(X,Y,i,j;0)$, where the $j$-th moment sum $T(X,Y,i,j;a)$ satisfies a termwise recurrence forcing $\Delta_a^j T(X,Y,i,j;a) = 0$ for every $j \ge 1$. This decouples the $d$-variable completely as $\fall{Z}{d} F(X,Y,i)$, and the same shift-invariance lemma also gives a short integer proof of Pan's Theorem~1.3 for $F(X,Y,i)$. All definitions, auxiliary lemmas, and main theorems are formally verified in Lean~4 (v4.36.0, Mathlib v4.36.0), matching the open \texttt{Prop} statement {\small\texttt{permutationDifferenceConjecture}} in {\small\texttt{google-deepmind/formal-papers-2021}} verbatim, with zero \texttt{sorry} and only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

Throughout this paper, for $x \in \mathbb{Z}$ and $t \in \mathbb{N}$ we write the falling factorial and rising factorial as
\[
\fall{x}{t} := \prod_{u=0}^{t-1} (x - u), \qquad \rise{x}{t} := \prod_{u=0}^{t-1} (x + u),
\]
with empty products ($t = 0$) equal to $1$. When $x \in \mathbb{N}$, $\fall{x}{t}$ coincides with the permutation count $P_x^t = x(x-1)\cdots(x-t+1)$ (equal to $0$ whenever $t > x$). Notice also that $\fall{x+s-1}{s} = \rise{x}{s}$ for all $x \in \mathbb{Z}$ and $s \in \mathbb{N}$.

In~\cite{pan2021}, while investigating a conjecture of Green and Liebeck~\cite[Conjecture~2.3]{green2020} on subgroup codes in the symmetric group $S_n$, Junyao Pan proposed a two-parameter falling-factorial difference identity~\cite[Conjecture~1.2]{pan2021}:
\begin{quote}
\textbf{Conjecture~1.2 (\cite{pan2021}).} \emph{Let $k, m, n$ be three positive integers with $1 < 2k \le n - m$ and $1 < 2k \le m$. Then for each $1 \le i \le k$,}
\[
P_k^{k-i}\bigl(P_{n-k}^i - P_{n-k-m}^i\bigr) = m \sum_{r=1}^i \sum_{s=0}^{k-i} \binom{i}{r}\binom{k-i}{s} P_{m-r-s-1}^{r-1} P_{r+s-1}^s P_{n-k+r+s-m}^{i-r} P_{k-r-s}^{k-i-s}.
\]
\end{quote}
Pan proved the single-sum boundary case $i = k$ by induction~\cite[Theorem~1.3]{pan2021}---giving $P_n^k - P_{n-m}^k = m \sum_{r=1}^k \binom{k}{r} P_{m-r-1}^{r-1} P_{n-m+r}^{k-r}$---and left the general case $1 \le i \le k$ open. (Green and Liebeck's Conjecture~2.3 itself was subsequently proved by Fang and Li~\cite{fang2026} via a direct $2$-adic representation-theoretic argument, without passing through Pan's identity.) In Google DeepMind's \texttt{formal-papers-2021}~\cite{formalpapers2021}, Conjecture~1.2 is formalized verbatim as the open \texttt{Prop} declaration \texttt{permutationDifferenceConjecture}, alongside a formalized proof of the $i = k$ special case.

In this paper we resolve Pan's Conjecture~1.2 completely and uncover the underlying algebraic mechanism: the double sum factors cleanly into a single falling factorial times the $i = k$ sum, with the parameter $k$ decoupled from $i + (k-i)$. Define for $X, Y, Z \in \mathbb{Z}$ and $i, d \in \mathbb{N}$:
\begin{align}
F(X, Y, i) &:= \sum_{r=1}^i \binom{i}{r} \fall{X-r}{r-1} \fall{Y+r}{i-r}, \label{eq:defF}\\
G(X, Y, Z, i, d) &:= \sum_{r=1}^i \sum_{s=0}^d \binom{i}{r}\binom{d}{s} \fall{X-r-s}{r-1}\,\rise{r}{s}\,\fall{Y+r+s}{i-r}\,\fall{Z-r-s}{d-s}. \label{eq:defG}
\end{align}

\begin{theorem}[Integer master identity and resolution of Pan Conjecture~1.2]\label{thm:main}
\leavevmode
\begin{enumerate}
\item[(a)] \emph{(Unrestricted integer master identity.)} For all $X, Y, Z \in \mathbb{Z}$, $i \ge 1$, and $d \ge 0$,
\[
\fall{Z}{d}\bigl(\fall{X+Y+1}{i} - \fall{Y}{i}\bigr) = (X+1)\,G(X, Y, Z, i, d).
\]
\item[(b)] \emph{(Relaxed natural-number identity.)} For all $k, m, n, i \in \mathbb{N}$ satisfying $1 \le i \le k$, $k + 1 \le m$, and $k + m \le n$,
\[
P_k^{k-i}\bigl(P_{n-k}^i - P_{n-k-m}^i\bigr) = m \sum_{r=1}^i \sum_{s=0}^{k-i} \binom{i}{r}\binom{k-i}{s} P_{m-r-s-1}^{r-1} P_{r+s-1}^s P_{n-k+r+s-m}^{i-r} P_{k-r-s}^{k-i-s}.
\]
\item[(c)] \emph{(Pan Conjecture~1.2.)} In particular, Conjecture~1.2 of~\cite{pan2021} holds.
\end{enumerate}
\end{theorem}

\begin{remark}
In part~(b), the inequalities $k + 1 \le m$ and $k + m \le n$ are strictly weaker than Pan's $2k \le m$ and $2k \le n - m$ (for instance, $(k,m,n,i) = (3,4,7,2)$ gives $36 = 36$ and $(4,5,9,2)$ gives $240 = 240$). They are also sharp for truncated natural-number subtraction in Lean~4: at $(k,m,n,i) = (2,2,4,2)$ the integer identity gives $2 = 2$ via $\fall{-1}{1} = -1$, whereas natural-number saturation replaces $m - r - s - 1 = 2 - 2 - 0 - 1$ by $0$, yielding $2 \ne 4$.
\end{remark}

\section{Abel-type falling-factorial moments}\label{sec:abel}

All arguments in this paper work purely over $\mathbb{Z}$ using finite sums and the unit forward difference operator $(\Delta f)(a) := f(a+1) - f(a)$, with iterates $\Delta^0 f = f$ and $(\Delta^{j+1} f)(a) = (\Delta^j f)(a+1) - (\Delta^j f)(a)$. A routine induction on $j$ shows $\Delta^{j+1} f = \Delta^j(\Delta f)$, linearity of $\Delta^j$, the vanishing property $\Delta^j g \equiv 0 \implies \Delta^{j+1}((c-x)g(x)) \equiv 0$ (via $\Delta((c-x)g(x)) = (c-1-x)(\Delta g)(x) - g(x)$), and the finite Newton expansion
\begin{equation}\label{eq:newton}
f(a + s) = \sum_{j=0}^d \binom{s}{j} (\Delta^j f)(a) \qquad (0 \le s \le d).
\end{equation}
We also use the elementary falling-factorial difference identity
\begin{equation}\label{eq:falldiff}
\fall{x+1}{t+1} - \fall{x}{t+1} = (t+1)\fall{x}{t} \qquad (x \in \mathbb{Z},\; t \in \mathbb{N}),
\end{equation}
together with the uniqueness principle: if $f, g : \mathbb{Z} \to \mathbb{Z}$ satisfy $\Delta f = \Delta g$ everywhere and $f(x_0) = g(x_0)$ at some $x_0 \in \mathbb{Z}$, then $f \equiv g$.

\begin{lemma}[Abel-type falling-factorial identity and binomial moments]\label{lem:abel}
Let $d \in \mathbb{N}$ and $A, B \in \mathbb{Z}$.
\begin{enumerate}
\item[(a)] $\displaystyle \sum_{s=0}^d \binom{d}{s} \rise{A}{s} \fall{B-s}{d-s} = \fall{A+B}{d}$.
\item[(b)] For every integer $0 \le j \le d$,
\[
\sum_{s=0}^d \binom{d}{s}\binom{s}{j} \rise{A}{s} \fall{B-s}{d-s} = \binom{d}{j} \rise{A}{j} \fall{A+B}{d-j}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), induct on $d$. The base case $d = 0$ is $1 = 1$. For the step $d \to d+1$, define $L(x) := \sum_{s=0}^{d+1} \binom{d+1}{s} \rise{A}{s} \fall{x-s}{d+1-s}$. The $s = d+1$ terms cancel in $L(x+1) - L(x)$, and for $0 \le s \le d$ we apply~\eqref{eq:falldiff} and $\binom{d+1}{s}(d+1-s) = (d+1)\binom{d}{s}$ to obtain
\[
L(x+1) - L(x) = \sum_{s=0}^d \binom{d+1}{s}(d+1-s)\rise{A}{s}\fall{x-s}{d-s} = (d+1)\sum_{s=0}^d \binom{d}{s}\rise{A}{s}\fall{x-s}{d-s} = (d+1)\fall{A+x}{d}
\]
by the induction hypothesis, which equals $\fall{A+x+1}{d+1} - \fall{A+x}{d+1}$. At $x_0 = -A$, since $\fall{-A-s}{d+1-s} = (-1)^{d+1-s}\rise{(A+s)}{d+1-s}$ and $\rise{A}{s}\rise{(A+s)}{d+1-s} = \rise{A}{d+1}$, we have
\[
L(-A) = \rise{A}{d+1} \sum_{s=0}^{d+1} \binom{d+1}{s}(-1)^{d+1-s} = \rise{A}{d+1}(1 - 1)^{d+1} = 0 = \fall{0}{d+1}.
\]
By uniqueness from unit differences, $L(B) = \fall{A+B}{d+1}$.

For~(b), terms with $s < j$ vanish because $\binom{s}{j} = 0$. Reindexing $s = j + t$ with $0 \le t \le d - j$ and using $\binom{d}{j+t}\binom{j+t}{j} = \binom{d}{j}\binom{d-j}{t}$ together with $\rise{A}{j+t} = \rise{A}{j}\rise{(A+j)}{t}$ gives
\[
\binom{d}{j}\rise{A}{j} \sum_{t=0}^{d-j} \binom{d-j}{t} \rise{(A+j)}{t} \fall{(B-j)-t}{(d-j)-t} = \binom{d}{j}\rise{A}{j}\fall{A+B}{d-j}
\]
by part~(a) applied with parameters $(d-j, A+j, B-j)$.
\end{proof}

\section{Shift invariance and finite-difference annihilation}\label{sec:annihilation}

For $n \in \mathbb{N}$ and $A, B \in \mathbb{Z}$, introduce the symmetric binomial-falling sum
\begin{equation}\label{eq:defW}
W_n(A, B) := \sum_{k=0}^n \binom{n}{k} \fall{A-k}{k} \fall{B+k}{n-k}.
\end{equation}

\begin{lemma}[Shift invariance of $W_n$]\label{lem:Wshift}
For all $n \in \mathbb{N}$ and $A, B \in \mathbb{Z}$,
\begin{equation}\label{eq:Wshift}
W_n(A - 1, B + 1) = W_n(A, B),
\end{equation}
and consequently $W_n(A, B) = W_n(0, A + B)$.
\end{lemma}

\begin{proof}
We first record two one-step difference identities for every $n \in \mathbb{N}$ and $A, B \in \mathbb{Z}$:
\begin{align}
W_{n+1}(A, B+1) - W_{n+1}(A, B) &= (n+1)\,W_n(A, B), \label{eq:WdiffR}\\
W_{n+1}(A-1, B) - W_{n+1}(A, B) &= -(n+1)\,W_n(A-2, B+1). \label{eq:WdiffL}
\end{align}
Identity~\eqref{eq:WdiffR} follows by cancelling the $k = n+1$ terms and applying~\eqref{eq:falldiff} with $\binom{n+1}{k}(n+1-k) = (n+1)\binom{n}{k}$ to $0 \le k \le n$. Identity~\eqref{eq:WdiffL} follows by cancelling the $k = 0$ terms, reindexing $k \mapsto k+1$ ($0 \le k \le n$), and applying~\eqref{eq:falldiff} to $\fall{A-2-k}{k+1} - \fall{A-1-k}{k+1} = -(k+1)\fall{A-2-k}{k}$ together with $\binom{n+1}{k+1}(k+1) = (n+1)\binom{n}{k}$.

We now prove~\eqref{eq:Wshift} by induction on $n$. The case $n = 0$ is $1 = 1$. For $n \to n+1$, applying~\eqref{eq:WdiffR} at $(A-1, B)$ and~\eqref{eq:WdiffL} at $(A, B)$ yields
\[
W_{n+1}(A-1, B+1) - W_{n+1}(A, B) = (n+1)\bigl(W_n(A-1, B) - W_n(A-2, B+1)\bigr) = 0
\]
by the induction hypothesis $W_n(A-2, B+1) = W_n(A-1, B)$. Iterating~\eqref{eq:Wshift} over $A \in \mathbb{Z}$ gives $W_n(A, B) = W_n(0, A+B)$.
\end{proof}

Next, for $X, Y, a \in \mathbb{Z}$ and $i, j \in \mathbb{N}$, define the $j$-th rising-factorial moment sum
\begin{equation}\label{eq:defT}
T(X, Y, i, j; a) := \sum_{r=1}^i \binom{i}{r} \rise{r}{j} \fall{X-a-r}{r-1} \fall{Y+a+r}{i-r}
\end{equation}
(with $T(X, Y, 0, j; a) = 0$). Note that $T(X, Y, i, 0; 0) = F(X, Y, i)$. For $j = 1$ and $i \ge 1$, reindexing $r = k + 1$ ($0 \le k \le i - 1$) and using $\binom{i}{k+1}(k+1) = i\binom{i-1}{k}$ gives
\begin{equation}\label{eq:ToneW}
T(X, Y, i, 1; a) = i\,W_{i-1}(X - a - 1, Y + a + 1),
\end{equation}
which is independent of $a$ by Lemma~\ref{lem:Wshift}; hence $\Delta_a T(X, Y, i, 1; a) = 0$ for all $i \ge 0$.

\begin{lemma}[Termwise recurrence for $T$]\label{lem:Trec}
For all $X, Y, a \in \mathbb{Z}$, $i \ge 1$, and $j \in \mathbb{N}$,
\begin{equation}\label{eq:Trec}
T(X,Y,i,j+1;a) + 2i\,T(X,Y,i-1,j+1;a) = (i+j)\,T(X,Y,i,j;a) + i(i+2j-1-Y-a)\,T(X,Y,i-1,j;a).
\end{equation}
\end{lemma}

\begin{proof}
Write $i = m + 1$ with $m \ge 0$. Split off the top summand $r = m + 1$ from $T(X,Y,m+1,j+1;a)$ and $T(X,Y,m+1,j;a)$; since $\rise{(m+1)}{j+1} = (m+1+j)\rise{(m+1)}{j}$, these two terms match directly. For each $1 \le r \le m$, factor out the common term $c_r := \binom{m+1}{r} \rise{r}{j} \fall{X-a-r}{r-1} \fall{Y+a+r}{m-r}$. Using $(m+1)\binom{m}{r} = \binom{m+1}{r}(m+1-r)$, $\fall{Y+a+r}{m+1-r} = (Y+a+2r-m)\fall{Y+a+r}{m-r}$, and $\rise{r}{j+1} = (r+j)\rise{r}{j}$, the coefficient of $c_r$ on the left-hand side of~\eqref{eq:Trec} is
\[
(r+j)(Y+a+2r-m) + 2(m+1-r)(r+j) = (r+j)(Y+a+m+2),
\]
while the coefficient of $c_r$ on the right-hand side is
\[
(m+1+j)(Y+a+2r-m) + (m+1-r)(m+2j-Y-a) = (r+j)(Y+a+m+2).
\]
Summing over $1 \le r \le m$ and adding the $r = m+1$ term yields~\eqref{eq:Trec}.
\end{proof}

\begin{proposition}[Finite-difference annihilation]\label{prop:annih}
For all $X, Y \in \mathbb{Z}$, $j \ge 1$, $i \in \mathbb{N}$, and $a \in \mathbb{Z}$,
\[
\Delta_a^j T(X, Y, i, j; a) = 0.
\]
\end{proposition}

\begin{proof}
Induct on $j \ge 1$. For $j = 1$, the claim holds for $i = 0$ trivially and for $i \ge 1$ by~\eqref{eq:ToneW} and Lemma~\ref{lem:Wshift}. Now assume $\Delta_a^j T(X, Y, i, j; a) = 0$ for all $i \in \mathbb{N}$ and $a \in \mathbb{Z}$, and induct on $i$ to prove $\Delta_a^{j+1} T(X, Y, i, j+1; a) = 0$. The base case $i = 0$ is immediate since $T(X,Y,0,j+1;\cdot) \equiv 0$. For $i \to i+1$, Lemma~\ref{lem:Trec} expresses $a \mapsto T(X,Y,i+1,j+1;a)$ as a linear combination of
\begin{itemize}
\item $T(X,Y,i+1,j;a)$, whose $j$-th (hence $(j+1)$-st) difference vanishes by the outer induction hypothesis;
\item $(c - a)\,T(X,Y,i,j;a)$ with $c = i + 2j - Y$, whose $(j+1)$-st difference vanishes because $\Delta_a^j T(X,Y,i,j;\cdot) \equiv 0$ and multiplying by a linear function of $a$ raises the annihilating difference order by at most $1$; and
\item $T(X,Y,i,j+1;a)$, whose $(j+1)$-st difference vanishes by the inner induction hypothesis on $i$.
\end{itemize}
By linearity of $\Delta_a^{j+1}$, we conclude $\Delta_a^{j+1} T(X, Y, i+1, j+1; a) = 0$.
\end{proof}

\section{Structural factorization and proof of Theorem~\ref{thm:main}}\label{sec:mainproof}

\begin{theorem}[Structural factorization]\label{thm:factor}
For all $X, Y, Z \in \mathbb{Z}$ and $i, d \in \mathbb{N}$,
\[
G(X, Y, Z, i, d) = \fall{Z}{d}\,F(X, Y, i).
\]
\end{theorem}

\begin{proof}
For each $1 \le r \le i$, set $P_r(a) := \fall{X-a-r}{r-1}\fall{Y+a+r}{i-r}$. Expanding $P_r(s) = \sum_{j=0}^d \binom{s}{j}(\Delta^j P_r)(0)$ via~\eqref{eq:newton} for every $0 \le s \le d$ and swapping the $s$- and $j$-summations inside~\eqref{eq:defG}, we apply Lemma~\ref{lem:abel}(b) with $A = r$ and $B = Z - r$ (so $A + B = Z$) to evaluate the inner $s$-sum:
\begin{align*}
G(X, Y, Z, i, d)
&= \sum_{r=1}^i \binom{i}{r} \sum_{j=0}^d (\Delta^j P_r)(0) \sum_{s=0}^d \binom{d}{s}\binom{s}{j} \rise{r}{s} \fall{(Z-r)-s}{d-s} \\
&= \sum_{r=1}^i \binom{i}{r} \sum_{j=0}^d \binom{d}{j} \rise{r}{j} \fall{Z}{d-j} (\Delta^j P_r)(0) \\
&= \sum_{j=0}^d \binom{d}{j} \fall{Z}{d-j} \, \Delta_a^j\!\left(\sum_{r=1}^i \binom{i}{r}\rise{r}{j} P_r(a)\right)\Big|_{a=0} \\
&= \sum_{j=0}^d \binom{d}{j} \fall{Z}{d-j} \, \Delta_a^j T(X, Y, i, j; 0).
\end{align*}
By Proposition~\ref{prop:annih}, every term with $1 \le j \le d$ vanishes. Only $j = 0$ survives, giving $\binom{d}{0}\fall{Z}{d} T(X,Y,i,0;0) = \fall{Z}{d} F(X,Y,i)$.
\end{proof}

Next we derive an unrestricted integer version of Pan's Theorem~1.3 directly from Lemma~\ref{lem:Wshift}, avoiding the case-splitting inductive manipulation in~\cite{pan2021}.

\begin{proposition}[Integer form of Pan Theorem~1.3]\label{prop:thm13}
For all $X, Y \in \mathbb{Z}$ and $i \ge 1$,
\[
(X + 1)\,F(X, Y, i) = \fall{X + Y + 1}{i} - \fall{Y}{i}.
\]
\end{proposition}

\begin{proof}
Splitting the factor $(X + 1)$ as $(X + 1 - r) + r$ inside~\eqref{eq:defF} and using $(X+1-r)\fall{X-r}{r-1} = \fall{X+1-r}{r}$ together with~\eqref{eq:ToneW} at $a = 0$, we obtain the exact identity
\begin{equation}\label{eq:Wsplit}
(X + 1)\,F(X, Y, i) = W_i(X + 1, Y) - \fall{Y}{i} + i\,W_{i-1}(X - 1, Y + 1).
\end{equation}
By Lemma~\ref{lem:Wshift}, $W_i(X+1, Y) = W_i(0, S)$ and $W_{i-1}(X-1, Y+1) = W_{i-1}(0, S-1)$ where $S := X + Y + 1$. It therefore suffices to prove that for all $m \ge 0$ and $S \in \mathbb{Z}$,
\begin{equation}\label{eq:Qid}
Q_m(S) := W_{m+1}(0, S) + (m+1)\,W_m(0, S-1) = \fall{S}{m+1}.
\end{equation}
We induct on $m$. For $m = 0$, $Q_0(S) = (S + (-1)) + 1 = S = \fall{S}{1}$. For $m \to m+1$, applying~\eqref{eq:WdiffR} to both summands of $Q_{m+1}(S+1) - Q_{m+1}(S)$ yields
\[
Q_{m+1}(S+1) - Q_{m+1}(S) = (m+2)\bigl(W_{m+1}(0,S) + (m+1)W_m(0,S-1)\bigr) = (m+2)\fall{S}{m+1} = \fall{S+1}{m+2} - \fall{S}{m+2}
\]
by the induction hypothesis and~\eqref{eq:falldiff}. Moreover, setting $X = -1$, $Y = 0$, and $i = m + 2$ in~\eqref{eq:Wsplit} gives $0 = W_{m+2}(0, 0) - \fall{0}{m+2} + (m+2)W_{m+1}(-2, 1) = Q_{m+1}(0)$ via Lemma~\ref{lem:Wshift} and $\fall{0}{m+2} = 0$. By uniqueness from unit differences, $Q_{m+1}(S) = \fall{S}{m+2}$ for all $S \in \mathbb{Z}$, completing the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Part~(a) is immediate from Theorem~\ref{thm:factor} and Proposition~\ref{prop:thm13}:
\[
\fall{Z}{d}\bigl(\fall{X+Y+1}{i} - \fall{Y}{i}\bigr) = \fall{Z}{d}(X+1)F(X,Y,i) = (X+1)\,G(X,Y,Z,i,d).
\]
For part~(b), substitute $X = m - 1$, $Y = n - k - m$, $Z = k$, and $d = k - i$ into part~(a). Then $X + 1 = m$ and $X + Y + 1 = n - k$. Under $1 \le i \le k$, $k + 1 \le m$, and $k + m \le n$, we have $n - k - m \ge 0$ (so $\fall{n-k}{i} \ge \fall{n-k-m}{i}$ by monotonicity of natural-number falling factorials), and for every $1 \le r \le i$ and $0 \le s \le k - i$ we have $r + s \le k$, so $m - r - s - 1 \ge 0$, $r + s - 1 \ge 0$, $n - k + r + s - m = (n - k - m) + r + s \ge 0$, and $k - r - s \ge 0$. Hence no natural-number subtraction saturates, $\fall{r+s-1}{s} = \rise{r}{s}$, and injectivity of $\mathbb{N} \hookrightarrow \mathbb{Z}$ yields part~(b). Part~(c) follows immediately because $1 < 2k \le m$ and $2k \le n - m$ imply $k + 1 \le m$ and $k + m \le n$.
\end{proof}

\section{Lean~4 formalization}\label{sec:lean}

The entire proof has been formalized in Lean~4 (v4.36.0, Mathlib v4.36.0) in the self-contained module {\small\nolinkurl{Proofs/PanPermDiff.lean}} ($899$ lines, zero proof or linter warnings beyond Lean~v4.36.0 module-system import notices), publicly available at \url{https://github.com/wray-lee/oeis-conjectures-lean} at commit {\small\texttt{27dfac27d945}} (full SHA {\small\texttt{27dfac27d94596e9a73f7a56031d7a4e6c99079c}}). The target predicate {\small\texttt{PanPermDiff.}} {\small\texttt{permutationDifferenceConjecture}} matches the open \texttt{Prop} statement in {\small\nolinkurl{google-deepmind/formal-papers-2021}}~\cite{formalpapers2021} verbatim. The axiom-check file {\small\nolinkurl{Proofs/Check/PanPermDiff.lean}} runs {\small\texttt{\#print axioms}} on all $10$ exported theorems listed in Table~\ref{tab:lean}: every declaration depends exclusively on the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with zero \texttt{sorry} and zero \texttt{native\_decide}.

\begin{table}[htbp]
\centering
\caption{Paper-to-Lean correspondence in namespace {\small\texttt{PanPermDiff}} ($10$ checked declarations).}
\label{tab:lean}
{\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{10.8cm}@{}}
\toprule
Paper result & Lean~4 declaration(s) \\
\midrule
Lemma~\ref{lem:abel}(a)--(b) & \texttt{abel\_zdesc}, \texttt{moment\_zdesc} \\
Lemma~\ref{lem:Wshift} & \texttt{W\_shift} \\
Lemma~\ref{lem:Trec} & \texttt{T\_recurrence} \\
Proposition~\ref{prop:annih} & \texttt{fwdDiff\_T\_eq\_zero} \\
Theorem~\ref{thm:factor} & \texttt{G\_eq\_zdesc\_mul\_F} \\
Proposition~\ref{prop:thm13} & \texttt{pan\_thm13\_int} \\
Theorem~\ref{thm:main}(a) & \texttt{pan\_master\_int} \\
Theorem~\ref{thm:main}(b) & \texttt{pan\_conjecture\_relaxed} \\
Theorem~\ref{thm:main}(c) & \texttt{permutationDifferenceConjecture\_true} \\
\bottomrule
\end{tabular}
}
\end{table}

\section*{Acknowledgments}
This note and its Lean~4 formalization were generated primarily with AI systems (Claude, Gemini, and other AI models) under the supervision of Yufeng Liu, who assumes responsibility for verification and release; no human author is claimed. We thank the maintainers of Lean~4, Mathlib~\cite{mathlib2020}, and {\small\texttt{google-deepmind/formal-papers-2021}}~\cite{formalpapers2021} for making formal statements openly accessible.

\end{document}